\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\eps}{\varepsilon}

\title{Classical noisy reservoirs beat the repetition rate:\\a memory exponent of at least $\ln 2 \cdot q^2/(1-q^2)$}
\author{Sebastian Senge\\Independent Researcher}
\date{11 November 2026}

\begin{document}
\maketitle

\begin{abstract}
In the model of noisy quantum reservoirs of [1], each time step resets $k$ input qubits, applies a fixed unitary and depolarises every qubit with keep probability $q$. Reference [1] shows that the largest memory depth $W_{q,k}(\eps)$ is exponential in $k$. Per input qubit, its lower bound grows by $e^{\alpha_q}$ with $\alpha_q = \tfrac12\ln(1/(1-q^2))$, the exact rate of a repetition-code reservoir, and its upper bound by $2^{\beta_q}$. Reference [1] asks how to close this gap and whether a quantum code can beat $\alpha_q$.\\
We show that a classical reversible reservoir already has the larger exponent
\[
\liminf_{k\to\infty}\frac1k \ln W_{q,k}(\eps) \;\ge\; \gamma_q = \ln 2\cdot\frac{q^2}{1-q^2} \;\ge\; 2\ln 2\cdot\alpha_q
\]
for every $0<q<1$ and $0<\eps<1$. The reservoir keeps many more copies of the stored bit than it has input qubits, and uses the fresh qubits only to compress the error pattern. With this bound, the ratio between the upper and the lower exponent drops from $\beta_q\ln 2/\alpha_q$ to at most $(1+q^2)/(q(1-q))$.\\
For a variant that maps error classes to error classes, the flip rate is given exactly by a random walk on the error weight. At finite $k$ this gives larger values still, for example a growth of $5.5$ to $6.9$ nats per input qubit at $q = 0.9$ for $k\le 30$, against $\alpha_{0.9} = 0.83$.
\end{abstract}

\section{Introduction}

Reservoir computing feeds a time series into a fixed dynamical system and reads out a trained function of its state. For a noisy quantum reservoir the relevant question is how long the state keeps information about past inputs. Reference [1] makes this precise. A reservoir of $n$ qubits receives one classical input $u_t$ per step. In each step
\begin{enumerate}
\item $k$ input qubits are discarded and reinitialised in an encoding state $\sigma(u_t)$;
\item a fixed unitary $U$ acts on all $n$ qubits;
\item every qubit is depolarised, keeping its state with probability $q$.
\end{enumerate}
The echo state is the state after infinitely many steps; it depends only on the input history. The memory depth $W(\eps)$ is the smallest $L$ such that any two histories that agree on their last $L$ inputs give echo states within trace distance $\eps$. Write $W_{q,k}(\eps)$ for the largest memory depth over all reservoirs with $k$ input qubits, any $n$, any encoding and any $U$.

Reference [1, Theorem 1] proves that $W_{q,k}(\eps)$ is exponential in $k$:
\begin{itemize}
\item for every reservoir, $W(\eps) \le \lceil \delta^{-1}\ln(1/\eps)\rceil$ with $\delta^{-1} = 2^{(1+4q)/(1-q)}\,2^{\beta_q k}$ and $\beta_q = q(1+q^2)/((1-q)(1-q^2))$;
\item a repetition-code reservoir with $k$ input qubits has $W(\eps)\ge \tfrac14 e^{\alpha_q(k-3)}\ln(q/\eps)$ when $e^{\alpha_q(k-3)}\ge 4$.
\end{itemize}
Per input qubit the two bounds grow by $e^{\alpha_q}$ and $2^{\beta_q}$; at $q = 0.5$ these are $e^{0.144}$ and $e^{1.155}$, at $q = 0.9$ they are $e^{0.83}$ and $e^{59.4}$. Reference [1] lists the gap between the exponents as an open problem, and asks whether quantum error correction can beat the classical rate $\alpha_q$, which is the exact rate of the majority-vote repetition reservoir [1, Sec.~III G].

\paragraph{Results.} Theorem~\ref{thm:main} gives a classical reservoir with exponent at least $\gamma_q = \ln 2\cdot q^2/(1-q^2)$. The repetition reservoir spends its $k$ fresh qubits on rewriting all copies of the stored bit. Ours keeps $r\gg k$ copies and spends the fresh qubits on removing entropy from the error pattern: in every step, the error pattern relative to the majority is compressed into a pattern of smaller weight plus $k-2$ garbage bits, which leave with the discarded input qubits. The comparison is at the same number $k$ of input qubits, as in [1], whose upper bound holds for every $n$; the reservoir uses $n = r + k$ qubits with $n/k\to\infty$.

Proposition~\ref{prop:class} treats a variant in which every error weight class is mapped into one class. Its flip rate is then exact and computable from a random walk on $(r+1)/2$ states, and Table~\ref{tab:values} shows the resulting depths.

\begin{table}[h]
\centering
\begin{tabular}{cccccc}
\toprule
$q$ & $\alpha_q$ [1] & $2\ln2\cdot\alpha_q$ & $\gamma_q$ (Theorem~\ref{thm:main}) & finite-$k$ slope (Proposition~\ref{prop:class}) & $\beta_q\ln 2$ [1] \\
\midrule
0.5 & 0.144 & 0.199 & 0.231 & 0.29 to 0.34 & 1.155 \\
0.9 & 0.830 & 1.151 & 2.955 & 5.5 to 6.9 & 59.4 \\
\bottomrule
\end{tabular}
\caption{Exponents per input qubit, in nats. The finite-$k$ slope is the growth of $\ln(1/\lambda)$ between consecutive rows of Table~\ref{tab:values} ($k\le 40$, $r\le 2400$); it is not an asymptotic statement.}\label{tab:summary}
\end{table}

\section{The reservoir}\label{sec:res}

All states below are diagonal in the computational basis, and $U$ is a permutation of basis states, so the reservoir is a classical reversible circuit with noise. Depolarising a diagonal qubit with keep probability $q$ flips its bit with probability
\[
p = \frac{1-q}{2} < \frac12 .
\]

Take $r$ memory qubits, $r$ odd, and put $h = (r-1)/2$. Take $k = k'+2$ input qubits, reinitialised in $|c\rangle|b\rangle|0^{k'}\rangle$: $c = 1$ means ``store the bit $b$'' and $c=0$ means ``keep''. This is the input convention of the repetition reservoir of [1]. The permutation $U$ acts as follows on the memory string $x\in\{0,1\}^r$ and the input register.
\begin{enumerate}
\item \emph{Decode.} Let $m$ be the majority of $x$ and $e = x\oplus m^r$ its error pattern, of weight $|e|\le h$.
\item \emph{Compress.} Apply a fixed injective map $e\mapsto (e', g)$ from patterns of weight at most $h$ to pairs of a pattern $e'$ of weight at most $h$ and a string $g\in\{0,1\}^{k'}$. Write $g$ into the $k'$ fresh qubits.
\item \emph{Write or keep.} If $c = 0$, the new memory is $m^r\oplus e'$. If $c=1$, it is $b^r\oplus e'$, and $m$ is written into the qubit that held $b$.
\end{enumerate}
On the basis states with input register $|c\,b\,0^{k'}\rangle$ this map is injective: $c$ is kept, the majority of the new memory is $m$ (or $b$) because $|e'|\le h$, this recovers $e'$, and $(e',g)$ determines $e$; for $c=1$ the old majority is in the $b$ qubit. So it extends to a permutation of all basis states. The input qubits, including the garbage $g$ and the old majority, are discarded at the next step.

Write $w$ for the error weight of the memory relative to its current majority, measured right after $U$, so $0\le w\le h$. The noise layer turns it into $w - X + Y$ with independent $X\sim\Bin(w,p)$ and $Y\sim\Bin(r-w,p)$. If this exceeds $h$, the majority flips. Two choices of the compression map are used.

\paragraph{Index compression (Theorem~\ref{thm:main}).} Order the $2^{r-1}$ patterns of weight at most $h$ by weight, with any fixed order inside each weight, and number them $i = 0,\dots,2^{r-1}-1$. Map pattern $i$ to $e' = $ pattern $\lfloor i/2^{k'}\rfloor$ and $g = i \bmod 2^{k'}$. For $k'\le r-1$ this is a bijection onto $\{0,\dots,2^{r-1-k'}-1\}\times\{0,1\}^{k'}$. Since patterns are ordered by weight, every $e'$ has weight at most
\[
v(r,k') = \min\Big\{v : \sum_{u\le v}\binom ru \ge 2^{r-1-k'}\Big\}.
\]

\paragraph{Class compression (Proposition~\ref{prop:class}).} Choose a function $f$ on $\{0,\dots,h\}$ with $f(w)\le w$, greedily: class $w$, taken in increasing order, goes to the smallest class $v$ whose remaining capacity, $\binom rv 2^{k'}$ minus what earlier classes use, holds its $\binom rw$ patterns. Then fix an injective map that sends every pattern of weight $w$ to a pattern of weight $f(w)$.

\section{Memory depth from the flip rate}

\begin{lemma}[bias]\label{lem:bias}
Suppose that, in the echo state and for every input history, the majority flips in each noise layer with probability at most $\lambda$. Then $W(\eps)\ge \lceil (1-\eps)/(2\lambda)\rceil - 1$.
\end{lemma}

\begin{proof}
Take two histories that are equal except that at some step one stores $b = 0$ and the other $b = 1$, followed in both by $t$ steps of ``keep''. They agree on their last $t$ inputs. After the write, $t+1$ noise layers act: the one of the write step and $t$ later ones. Right after the write the majority is $b$, and if none of these layers flips it, the majority is still $b$. By the union bound, $P_b(\text{majority} = b)\ge 1-(t+1)\lambda$ for each $b$. The majority readout is a measurement, so the trace distance between the two echo states is at least
\[
P_0(\text{majority}=0) - P_1(\text{majority}=0) \ge 1 - 2(t+1)\lambda .
\]
If $1-2(t+1)\lambda > \eps$, the two echo states are more than $\eps$ apart, so $W(\eps)\ge t+1$. The largest such $t$ is $\lceil (1-\eps)/(2\lambda)\rceil - 2$.
\end{proof}

No symmetry between $b = 0$ and $b = 1$ is needed.

\section{The asymptotic exponent}

\begin{lemma}\label{lem:fstar}
With index compression, the majority flips in each noise layer with probability at most
\[
F^* = P(v - X + Y > h),\qquad v = v(r,k'),\ X\sim\Bin(v,p),\ Y\sim\Bin(r-v,p)\text{ independent},
\]
for every history and at every step. Hence $W(\eps)\ge\lceil(1-\eps)/(2F^*)\rceil - 1$.
\end{lemma}

\begin{proof}
The weight after noise is a sum over copies. A wrong copy stays wrong with probability $1-p$ and a correct copy becomes wrong with probability $p < 1-p$. Raising the weight before noise by one replaces a correct copy by a wrong one, so the weight after noise is stochastically increasing in the weight before it. Right after $U$ the weight is at most $v$, whatever the history and whether the step stores or keeps, since the new memory is $m^r\oplus e'$ or $b^r\oplus e'$. So the flip probability is at most its value at weight $v$, which is $F^*$. Lemma~\ref{lem:bias} gives the bound on $W$.
\end{proof}

Write $h_2(s) = -s\log_2 s - (1-s)\log_2(1-s)$ and, for $0\le s\le\frac12$,
\[
\Psi(s) = \sup_{\theta\ge 0}\Big[\theta\big(\tfrac12 - s\big) - (1-s)\ln(1-p+pe^{\theta}) - s\ln(1-p+pe^{-\theta})\Big].
\]

\begin{lemma}\label{lem:psi}
$\Psi$ is convex, nonincreasing and positive on $[0,\frac12)$, and $\Psi(\tfrac12 - u)\ge 2q^2u^2/(1-q^2) - Cu^3$ for $0\le u\le\frac12$, with $C$ depending only on $q$.
\end{lemma}

\begin{proof}
For fixed $\theta$ the bracket is affine in $s$, so $\Psi$ is convex, and it is finite. Its slope in $s$ is $-g(\theta)$ with $g(\theta) = \theta - \ln(1-p+pe^{\theta}) + \ln(1-p+pe^{-\theta})$. Here $g(0) = 0$, and with $x = pe^{\theta}$, $y = pe^{-\theta}$,
\[
g'(\theta) = 1 - \frac{x}{1-p+x} - \frac{y}{1-p+y} \ge 0
\iff xy\le(1-p)^2,
\]
which holds since $xy = p^2$. So every bracket is nonincreasing in $s$, and so is $\Psi$. At $\theta = 0$ the bracket vanishes and its derivative in $\theta$ is $(\frac12 - s) - (1-s)p + sp = (1-2s)(\frac12-p) > 0$ for $s < \frac12$, so $\Psi(s) > 0$.

For the expansion, put $s = \frac12 - u$. With $\ln(1-p+pe^{\pm\theta}) = \pm p\theta + \frac12p(1-p)\theta^2 + O(\theta^3)$, uniformly for $0\le\theta\le 1$, the bracket equals $(1-2p)u\theta - \frac12 p(1-p)\theta^2 + O(\theta^3)$. Take $\theta = (1-2p)u/(p(1-p))$, which is $O(u)$; for $u$ below a constant depending on $q$ this $\theta$ is at most $1$. Then the bracket is $(1-2p)^2u^2/(2p(1-p)) - O(u^3)$. With $1-2p = q$ and $p(1-p) = (1-q^2)/4$ this is $2q^2u^2/(1-q^2) - O(u^3)$. For larger $u$ the claim holds after enlarging $C$, since $\Psi\ge 0$.
\end{proof}

\begin{theorem}\label{thm:main}
For every $0<q<1$ and $0<\eps<1$,
\[
\liminf_{k\to\infty}\frac1k\ln W_{q,k}(\eps)\;\ge\;\gamma_q = \ln 2\cdot\frac{q^2}{1-q^2}.
\]
Moreover $\gamma_q\ge 2\ln 2\cdot\alpha_q$, and $\beta_q\ln 2/\gamma_q = (1+q^2)/(q(1-q))$.
\end{theorem}

\begin{proof}
Fix $0<\kappa<1$ and let $s_\kappa\in(0,\frac12)$ solve $h_2(s_\kappa) = 1-\kappa$. For each $k$ put $k' = k-2$ and let $r$ be the smallest odd integer with $r\ge k'/\kappa$, and use the index compression reservoir. Write $v = v(r,k')$.

\emph{The weight bound.} For $0\le u\le r$, $\binom ru\ge 2^{rh_2(u/r)}/(r+1)$, since $\binom ru 2^{-rh_2(u/r)}$ is the largest of the $r+1$ probabilities of $\Bin(r,u/r)$ [2, Sec.~11.1]. Also $v\le h$, since $\sum_{u\le h}\binom ru = 2^{r-1}$. So every $u\le h$ with $h_2(u/r)\ge (r-1-k')/r + \log_2(r+1)/r$ satisfies the condition defining $v$. Since $(r-1-k')/r\le 1-\kappa$ and $h_2$ is continuous and increasing on $[0,\frac12]$, $\limsup_k v/r\le s_\kappa$.

\emph{The tail bound.} For every $\theta\ge 0$, the exponential-moment bound $P(Y-X\ge a)\le e^{-\theta a}E e^{\theta(Y-X)}$ with $a = h+1-v$ gives
\[
\ln\frac1{F^*}\ \ge\ \theta(h+1-v) - (r-v)\ln(1-p+pe^{\theta}) - v\ln(1-p+pe^{-\theta}).
\]
Since $h+1 = (r+1)/2\ge r/2$, dividing by $r$ and taking the supremum over $\theta$ gives $\frac1r\ln(1/F^*)\ge\Psi(v/r)$. By Lemma~\ref{lem:psi}, $\Psi$ is nonincreasing and continuous on $(0,\frac12)$, so $\liminf_k\frac1r\ln(1/F^*)\ge\Psi(s_\kappa)$.

\emph{Combining.} In particular $F^*\to 0$, and by Lemma~\ref{lem:fstar}, $\ln W(\eps)\ge\ln(1/F^*) - O(1)$. Since $r/k\to 1/\kappa$,
\[
\liminf_{k\to\infty}\frac1k\ln W_{q,k}(\eps)\ \ge\ \frac{\Psi(s_\kappa)}{\kappa}.
\]

\emph{The limit $\kappa\to 0$.} Write $s_\kappa = \frac12 - u_\kappa$. Since $h_2(\frac12-u) = 1 - \frac{2}{\ln 2}u^2 + O(u^4)$, $u_\kappa^2 = \frac{\ln 2}2\kappa + O(\kappa^2)$. By Lemma~\ref{lem:psi},
\[
\frac{\Psi(s_\kappa)}{\kappa}\ \ge\ \frac{2q^2}{1-q^2}\cdot\frac{u_\kappa^2}{\kappa} - \frac{Cu_\kappa^3}{\kappa}\ \longrightarrow\ \ln 2\cdot\frac{q^2}{1-q^2}.
\]
Taking the supremum over $\kappa$ proves the first claim.

For the comparison, $\ln(1/(1-x))\le x/(1-x)$ with $x = q^2$ gives $\alpha_q\le q^2/(2(1-q^2))$, so $\gamma_q\ge 2\ln2\cdot\alpha_q$. Finally $\beta_q(1-q^2)/q^2 = (1+q^2)/(q(1-q))$.
\end{proof}

\begin{remark}
The convergence is slow but visible at moderate $k$. At $q = 0.9$ and $\kappa = 0.05$, the exact value $\frac1k\ln(1/F^*)$ is $2.09$, $2.17$ and $2.19$ at $k = 50$, $200$ and $400$, against the limit $\Psi(s_\kappa)/\kappa = 2.21$; at $\kappa = 10^{-5}$, $\Psi(s_\kappa)/\kappa = 2.955$, within $3\cdot10^{-4}$ of $\gamma_{0.9} = 2.9550$.
\end{remark}

\section{The exact finite walk}

\begin{proposition}\label{prop:class}
With class compression, the error weight $w$ right after $U$ is a random walk on $\{0,\dots,h\}$ whose next value depends only on the current one: from $w$ it moves to $f(w-X+Y)$ if $w-X+Y\le h$, and to $f(r-(w-X+Y))$ otherwise, with $X\sim\Bin(w,p)$, $Y\sim\Bin(r-w,p)$. It has a unique stationary distribution $\pi$. With $F(w) = P(w-X+Y>h)$ and
\[
\lambda_{r,k'} = \sum_{w}\pi(w)F(w),
\]
the reservoir has $W(\eps)\ge\lceil(1-\eps)/(2\lambda_{r,k'})\rceil - 1$.
\end{proposition}

\begin{proof}
Noise acts independently on the copies, so the weight after noise depends only on the weight before it, and the compression sends every pattern of weight $w'$ to weight $f(w')$, where $w'$ is measured relative to the new majority. Storing or keeping does not change the weight. This gives the walk. From every state it reaches $0$ in one step with positive probability (no wrong copy survives and no correct copy flips, and $f(0) = 0$), and it stays at $0$ with positive probability. So the walk has one recurrent class, which is aperiodic, and a unique stationary distribution $\pi$; the weight in the echo state has distribution $\pi$ at every step, whatever the inputs. The flip probability in each noise layer is then exactly $\lambda_{r,k'}$, and Lemma~\ref{lem:bias} applies.
\end{proof}

The stationary distribution is computed by elimination with sums of nonnegative numbers only [3], with the back substitution in logarithms, which keeps relative accuracy for flip rates far below machine precision. For $r = 41$, $k' = 8$, $q = 0.9$ the floating point value $\lambda = 5.71909962911\cdot10^{-12}$ agrees with an exact rational computation to all printed digits.

\begin{table}[h]
\centering
\begin{tabular}{cccccccc}
\toprule
$q$ & $k$ & $r$ & $\ln(1/\lambda)$ & $\ln W(0.01)$, Prop.~\ref{prop:class} & $\ln W(0.01)$, lower bound [1] & $\ln W(0.01)$, upper bound [1] \\
\midrule
0.9 & 5 & 1537 & 17.20 & 16.49 & 1.78 & 330.6 \\
0.9 & 10 & 2049 & 51.86 & 51.16 & 5.93 & 627.7 \\
0.9 & 15 & 1665 & 83.16 & 82.46 & 10.08 & 924.8 \\
0.9 & 20 & 2305 & 116.27 & 115.56 & 14.23 & 1222.0 \\
0.9 & 30 & 1793 & 171.06 & 170.35 & 22.54 & 1816.3 \\
0.5 & 5 & 7 & 2.16 & 1.39 & $0.27^*$ & 11.5 \\
0.5 & 10 & 347 & 3.85 & 3.14 & $0.98^*$ & 17.2 \\
0.5 & 15 & 1665 & 5.50 & 4.79 & 1.70 & 23.0 \\
0.5 & 20 & 2305 & 7.10 & 6.39 & 2.42 & 28.8 \\
0.5 & 30 & 1793 & 10.14 & 9.44 & 3.86 & 40.3 \\
0.5 & 40 & 1217 & 13.08 & 12.38 & 5.30 & 51.9 \\
\bottomrule
\end{tabular}
\caption{Class compression with the best odd $r\le 2400$. $^*$Outside the range $e^{\alpha_q(k-3)}\ge 4$ of the lower bound of [1], which needs $k\ge 13$ at $q = 0.5$; the formula is shown for comparison.}\label{tab:values}
\end{table}

At $q = 0.9$ and $k = 5$, for example, the memory depth at $\eps = 0.01$ is at least $1.4\cdot 10^7$ steps. The cap $r\le 2400$ is binding at $q = 0.9$, so these values understate the reservoir.

\section{Discussion}

\paragraph{Why $r\gg k$ helps.} At error fraction $s$, noise adds about $r[h_2(s+p(1-2s)) - h_2(s)]$ bits of entropy per step to the $r$ copies, and the $k'$ fresh qubits remove $k'$ bits. For $r\gg k'$ the error fraction settles near $\frac12$, where noise adds little entropy per copy, and a majority flip needs a deviation of order $\sqrt{\kappa}$ in the fraction, of cost of order $r\kappa = k'$. Theorem~\ref{thm:main} uses only one step of this deviation. A heuristic large-deviation computation over several steps, included with the code, gives a per-qubit exponent of about $0.28$ at $q=0.5$ and $6.1$ at $q=0.9$ at $\kappa = 0.01$, which suggests that $\gamma_q$ is not the best exponent of this family.

\paragraph{The open problems of [1].} The exponent $\alpha_q$ is the exact rate of the majority-vote repetition reservoir. The classical reservoirs here have exponent $\gamma_q$ or more, so the question in [1] whether quantum codes can do better may be read relative to this larger classical exponent. The factor $(1+q^2)/(q(1-q))$ between $\gamma_q$ and the upper exponent of [1] is still open. It tends to infinity as $q\to 0$ or $q\to 1$, and its smallest value is $2+2\sqrt2\approx 4.83$, at $q = \sqrt2 - 1$.

\section{Scope}

The reservoirs are classical and need $n/k\to\infty$; the theorem says nothing about reservoirs with $n$ proportional to $k$. The finite-$k$ values are lower bounds from Proposition~\ref{prop:class} for the best $r$ up to 2400, and the multi-step exponents of the discussion are estimates, not theorems.

\section*{Use of AI}

The results, the proofs, the scripts and this text were developed with Claude Opus 5.5 (Anthropic), under the direction of the author.

\section*{Code}

The scripts \texttt{check.py} and \texttt{ldp.py} are at \url{https://github.com/ssenge/ResearchResults}, folder \texttt{noisy-reservoir-memory}. \texttt{check.py} runs in about ten minutes with numpy and scipy. It checks the class map and explicit injective maps for $r\le 11$, compares the weight walk with an exact simulation of the full bit system for $r\le 11$, computes $\lambda$ in exact rational arithmetic for $r = 41$, reproduces Table~\ref{tab:values}, and evaluates the index compression bound at $k = 50$, $200$ and $400$.

\section*{References}

\begin{enumerate}
\item[{[1]}] M. Baumann, J. Stein, C. Linnhoff-Popien. The Fundamental Memory Ceiling of Noisy Quantum Reservoirs. arXiv:2610.26228 (2026).
\item[{[2]}] T. M. Cover, J. A. Thomas. Elements of Information Theory, 2nd ed. Wiley (2006).
\item[{[3]}] W. K. Grassmann, M. I. Taksar, D. P. Heyman. Regenerative analysis and steady state distributions for Markov chains. Operations Research 33, 1107-1116 (1985).
\end{enumerate}

\end{document}